\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\input{glyphtounicode}
\usepackage[utf8]{inputenc}
\usepackage{amssymb}
\usepackage[margin=1.1in]{geometry}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}

\newcommand{\eps}{\varepsilon}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\BPP}{\mathsf{BPP}}
\newcommand{\ket}[1]{|#1\rangle}
\newcommand{\bra}[1]{\langle #1|}
\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title{The EPR$^{*}$ problem with an efficiently approximable coefficient is in BPP}
\author{Chris Ozols}
\date{December 26, 2026}
\subjclass[2020]{68Q15 (primary), 68W20, 81P68 (secondary)}
\keywords{augmented EPR problem, local Hamiltonian, randomized algorithm, six-vertex model, heat bath, exterior algebra}

\hypersetup{pdftitle={The EPR* problem with an efficiently approximable coefficient is in BPP},pdfauthor={Chris Ozols}}

\begin{document}

\begin{abstract}
K.~Marwaha and J.~Sud asked whether the augmented EPR problem is in $\BPP$. We give an affirmative answer on arbitrary graphs with positive rational weights of polynomial magnitude and an inverse polynomial promise gap. One rational coefficient in $[-1,1]$ is supplied for all edges. For a fixed real coefficient omitted from the input, we show that the answer is affirmative if and only if the coefficient can be approximated with bounded error in randomized time polynomial in the reciprocal accuracy. The proof uses a heat bath for a six-vertex model in which either parity can be prescribed on each edge. Both results have been proved in Lean~4 without assumed theorems. The proofs were found by AI systems, as described in Section~\ref{sec:provenance}.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

In their paper on the complexity of the local Hamiltonian problem, K.~Marwaha and J.~Sud \cite[Section~1.1.2, p.~5]{MS} made the following conjecture.
\begin{quote}
\textbf{Conjecture 2.} \emph{The $\mathrm{EPR}^{*}$ problem is in $\BPP$.}
\end{quote}
This is also Question~14 of Singlet~\cite{Q14}. As in that question, one coefficient is shared by all edges. We prove the conjecture when the coefficient is supplied as a rational or is fixed and admits efficient randomized approximation. Some such condition is necessary, since by Theorem~\ref{thm:fixed} the conjecture fails for any uncomputable fixed coefficient omitted from the input.

A qubit has space $\mathbb C^2$ with orthonormal basis $\ket0,\ket1$. We write $\ket{ij}=\ket i\otimes\ket j$, $\bra v$ for the conjugate transpose of $\ket v$, and $P_v=\ket v\bra v$ for projection onto a unit vector $v$. The Bell basis consists of
\[
 \ket{\psi^\pm}=(\ket{01}\pm\ket{10})/\sqrt2,\qquad
 \ket{\phi^\pm}=(\ket{00}\pm\ket{11})/\sqrt2.
\]
For $-1\le b\le1$ the augmented EPR interaction of \cite[(2)]{MS} is
\[
 K_b=(b+1)P_{\psi^+}+(b-1)P_{\phi^-}.
\]
On $n$ qubits, with space $(\mathbb C^2)^{\otimes n}$, take a list of $m$ edges joining distinct vertices in $\{0,\ldots,n-1\}$, with positive rational weights $w_e$. Repeated edges and isolated vertices are allowed. Write
\[
 H_b=\sum_e w_e(K_b)_e,\qquad E_b=\lambda_{\min}(H_b),
\]
where the subscript $e$ denotes action on the two indicated factors and identity elsewhere. Given rational thresholds $L<U$, the problem is to distinguish $E_b\le L$ (low) from $E_b\ge U$ (high), promised that one holds. There is no promise on the spacing of the eigenvalues.

\subsection*{Input and time}
Write
\[
 W=\max\{1,\textstyle\sum_e w_e\},\qquad \Delta=\min\{1,U-L\}.
\]
We give $n,m$ in unary, then the endpoints and weight of each edge, then $L,U$, and, when supplied, a rational $c\in[-1,1]$. Unary $j$ means $j$ ones and a zero. Each endpoint is given by its bit length in unary followed by its bits, least significant first, with one bit for zero and no redundant high zeros. Reduced rationals use a sign bit (one for negative), then the numerator magnitude and positive denominator encoded as for endpoints. Write $N$ for the word length. For a fixed integer $k\ge1$ the size promises are
\begin{equation}\label{eq:size}
 W,\ 1/\Delta\ \le (N+2)^k.
\end{equation}
These bounds include the polynomial weights and inverse polynomial separation in $n$ of \cite[Section~1.1 and Definition~1]{MS}, since $n,m\le N$ and the sum is at most $m$ times a bound on each weight.

A promise problem is in $\BPP$ if a classical machine using independent fair bits takes polynomial time on every input and every sequence of bits and is correct with probability at least $2/3$ on promised inputs. We count bit operations. On words failing the encoding or size tests the machine may stop with either answer.

\begin{theorem}\label{thm:main}
There is a single randomized algorithm taking time polynomial in $N,W,1/\Delta$ on valid data with $c$ supplied. For every $b\in[-1,1]$ such that
\begin{equation}\label{eq:access}
 |b-c|\le \Delta/(16W),
\end{equation}
it gives the correct answer on promised inputs with probability at least $31/32$. In particular the augmented EPR problem with $b=c$ is in $\BPP$ under~\eqref{eq:size}.
\end{theorem}

\begin{theorem}\label{thm:fixed}
Fix $b\in[-1,1]$ and an integer $k\ge1$. With $c$ omitted, the problem under~\eqref{eq:size} is in $\BPP$ if and only if, on unary input $j\ge0$, a randomized algorithm in polynomial time can output a rational within $1/(j+1)$ of $b$ with probability at least $2/3$. In this case $b$ is computable.
\end{theorem}

\subsection*{Earlier results}
Marwaha and Sud \cite[Theorem~4]{MS} reduce the problem for the interaction
$\alpha P_{\psi^+}+\beta P_{\phi^+}+\gamma P_{\phi^-}$, with $\alpha\ge\beta\ge\gamma$ and $\beta\le0$, to augmented EPR. Their classification in Theorem~5 assumes Conjecture~2.

As Marwaha and Sud \cite[p.~5]{MS} note, the case $b=0$ is in $\BPP$ by the algorithm of Bravyi and Gosset for the ferromagnetic $XY$ model, and the case $b=1$ is in $\mathsf P$ by a result of Piddock and Montanaro. Indeed $K_1=2P_{\psi^+}$ is positive semidefinite and annihilates $\ket{00}$, so $E_1=0$.

At $b=-1$, conjugating $-K_b$ by $\operatorname{diag}(1,i)$ on both qubits gives $2P_{\phi^+}$, since this sends $\phi^-$ to $\phi^+$. Thus $-E_{-1}$ is twice the largest eigenvalue of $Q=\sum_e w_e(P_{\phi^+})_e$. This is ordinary EPR, up to normalization. Ju and Nagda \cite[Theorem~1]{JN} give an approximation ratio of $(1+\sqrt5)/4$ for this maximization. Apte, Lee, Marwaha, Parekh, Sinjorgo and Sud \cite[Theorems~1 and~2]{AL} use a semidefinite relaxation and a commuting circuit for $2Q$, with ratio at least $0.839511$. Such a guarantee allows an error proportional to the optimum, which can exceed the promise gap.

Chen and Liu \cite[Corollary~C.17]{CL} give a fully polynomial-time randomized approximation scheme for $\lambda_{\max}(Q)$ on general graphs with nonnegative rational weights, and for $\tr\exp(tQ)$ for rational $t>0$ with $t\sum_e w_e$ polynomially bounded. At $b=-1$, relative error $\Delta/(8W)$ gives error at most $\Delta/4$ in $E_{-1}$ since $\|Q\|\le W$. Their Corollary~C.16 approximately counts weighted Eulerian orientations of loopless four-regular multigraphs to arbitrary relative accuracy in randomized polynomial time in the input length and reciprocal accuracy. The weights of the six incoming pairs at each vertex are nonnegative rationals, equal on complementary pairs, and the three values satisfy the triangle inequalities.

We use Chen and Liu's idea of closing a symmetric product of linear factors into a trace, and the idea of penalizing violations of a constraint as in \cite[Section~2.3]{CL}. Zhang and Cui~\cite{ZC} give the trace reduction for augmented EPR on bipartite graphs, even with different rational coefficients on different edges. We use their rotation and their three local weights. They also interchange $\ket0$ and $\ket1$ on one color class to obtain the orientation problem of \cite{CL}. In an orientation exactly one end of each edge is incoming. On a general graph our reduction sometimes requires both ends to agree. We allow either parity on each edge and prove a bound on the mixing time when violations have a small positive weight. The proof writes the six weights as squared absolute values of the coordinates of an exterior product. The algorithm uses only rational numbers.

\section{From energy to a sum of positive weights}\label{sec:trace}

A gate has four distinct ports numbered $1,2,3,4$. Its states are the six two-element subsets of these ports, written also as four bits with ones on the subset. At each gate $v$ the weights $f_v(S)>0$ are equal on complementary states. We require each of the three values to be at most the sum of the other two. For $G\ge1$ gates pair all $4G$ ports into $M=2G$ wires. On each wire prescribe a parity, even or odd, for its two bits. For a choice $x$ of one state at each gate let $D(x)$ count the wires with the wrong parity. Put
\[
 Z(q)=\sum_x q^{D(x)}\prod_v f_v(x_v),\qquad 0\le q\le1,
\]
with $0^0=1$. We will estimate $Z(1/M)$.

All spaces in the proof are finite dimensional. We use inner products conjugate linear in the first entry and the induced operator norm. For a Hermitian matrix $A$ the extremes of $\ip{x}{Ax}$ on unit vectors are its extreme eigenvalues. Indeed, at a maximum $x$, varying along $y\perp x$ and $iy$ and renormalizing gives $\ip{y}{Ax}=0$ by differentiation. Thus $x$ is an eigenvector. Its orthogonal complement is invariant, so induction gives an orthonormal eigenbasis, in which the assertion follows. In particular an additive perturbation of norm at most $h$ between Hermitian matrices changes either extreme by at most $h$. We take square roots and logarithms of positive definite matrices in such a basis.

With no edges, $E_b=0$ and we compare zero with $(L+U)/2$. Otherwise delete isolated vertices and now let $n$ denote the remaining number. Tensoring by identities only repeats eigenvalues. Assume~\eqref{eq:access} throughout this section. Since $K_c-K_b=(c-b)(P_{\psi^+}+P_{\phi^-})$, the two projections being orthogonal, $|E_c-E_b|\le W|c-b|\le\Delta/16$.

\begin{lemma}\label{lem:period}
Set
\[
 \beta=\left\lceil\frac{64(n+6)}{\Delta}\right\rceil,\qquad
 r=\left\lceil\frac{512\beta W^2}{\Delta}\right\rceil,\qquad
 \delta=\frac{\beta}{r},\qquad t_e=\frac{\delta w_e}{2}.
\]
Let $F_e=I-t_e K'_e$, where the two-qubit matrix is
\[
 K'=c(P_{00}+P_{11})-\ket{00}\bra{11}-\ket{11}\bra{00}.
\]
Then $B=F_1\cdots F_m F_m\cdots F_1$ is positive definite and $\lambda=\|B\|$ satisfies
\[
 1/2\le\lambda\le2,\qquad
 |\lambda-(1-\delta E_b)|\le\delta\Delta/8.
\]
\end{lemma}
\begin{proof}
Use on each qubit the unitary with columns $u(1,1)^T,v(1,-1)^T$, where $u=(1-i)/2$ and $v=(-1-i)/2$. The columns are orthonormal. Since $2uv=-1$ and $u^2=-v^2=-i/2$, on two qubits this sends $\psi^+$ to $-\phi^-$ and $\phi^-$ to $-i\phi^+$. Thus $K_c$ becomes $(c+1)P_{\phi^-}+(c-1)P_{\phi^+}=K'$, and $H'=\sum_e w_e K'_e$ has minimum $E_c$.

We have $\|K'\|\le2$ and $\delta W^2\le\Delta/512$. Thus $2t_e<1$, each factor is positive definite, and $B$ is an invertible matrix times its adjoint. The sum of the norms of the changes from identity in this product is at most $s=2\delta W\le1/256$. On expanding, the terms of degree one sum to $-\delta H'$. The sum of norms at degree $j$ is at most $s^j/j!$, since the power counts each choice of distinct positions in all $j!$ orders. Hence
\[
 \|B-I+\delta H'\|\le e^s-1-s\le s^2/(2(1-s))\le s^2.
\]
This gives $\|B-I\|\le s+s^2\le2s$. Comparing largest eigenvalues with $I-\delta H'$ gives the remaining bound, since
\[
 s^2+\delta|E_c-E_b|\le (1/128+1/16)\delta\Delta\le\delta\Delta/8. \qedhere
\]
\end{proof}

\begin{lemma}\label{lem:wires}
There is a network as above with $G=2mr$, rational gate weights at most $2$, and
\[
 \lambda^r\le Z(0)=\tr(B^r)\le Z(1/M)\le 2^n e^4\lambda^r.
\]
\end{lemma}
\begin{proof}
Expand the trace in the basis of bit strings, inserting a sum over intermediate strings between successive factors. The final string equals the initial one. Each occurrence of $F_e$ is a gate. Qubits off $e$ propagate unchanged. Thus on each qubit we join the output of each occurrence using it to the input of the next such occurrence, cyclically. All omitted bits are determined by these wires since no qubit is isolated.

Order the two ends of each edge. Write the two inputs followed by the two outputs, in this order of ends, and add $0110$ modulo two at each gate. From $K'$ the complete table of nonzero entries is
\[
\begin{array}{c|c|c}
 \text{original}&\text{after addition}&\text{weight}\\ \hline
 0000,\ 1111&0110,\ 1001&1-ct_e\\
 0101,\ 1010&0011,\ 1100&1\\
 0011,\ 1100&0101,\ 1010&t_e .
\end{array}
\]
Since $0<t_e<1/2$ and $|c|\le1$, these weights are positive and at most $2$. The triangle inequalities follow from $|(1-ct_e)-1|\le t_e$ and $t_e\le2-ct_e$. The required parity on a wire is the sum modulo two of the two bits added at its ends. This makes the original bits equal. The change is bijective, proving the trace identity, and positivity of the eigenvalues gives the lower bound.

In fact the required parity is odd exactly when the qubit occurs in the same position at the two gates. Thus making every wire odd would require each qubit to have a fixed position, first or second, giving a two-coloring. Zhang and Cui~\cite{ZC} prove a stronger obstruction for $-1<c<1$. Even with an arbitrary invertible change of basis on each wire and its inverse at the other end, making every gate preserve the number of ones requires the graph to be bipartite. We keep both parities.

For an exact set $A$ of wrong wires, let $Z_A$ sum the products of gate weights over configurations with that set. In original bits each wrong wire requires a flip. Insert the unitary interchanging $\ket0$ and $\ket1$ on that qubit immediately after the source gate in the direction of propagation. This changes precisely the bit passed to the next use, even across the end of the trace. The expanded trace with all these insertions is therefore $Z_A\ge0$.

Assign each insertion to the copy of $B$ containing its source. At most $|A|$ copies change. The norm of each changed copy is at most $\prod(1+\|F_e-I\|)\le e^s\le2$, with the product over its occurrences, since flips have norm one. An unchanged copy has norm $\lambda\ge1/2$. Each diagonal entry is bounded in absolute value by the norm, so $Z_A\le 2^n\lambda^r4^{|A|}$. Summing $M^{-|A|}Z_A$ gives the upper bound by $(1+4/M)^M\le e^4$.
\end{proof}

\begin{lemma}\label{lem:compare}
If $Z(1/M)/2\le\widehat Z\le2Z(1/M)$, return low when
\[
 \widehat Z\ge a^r,\qquad a=\max\{0,1-\delta(L+U)/2\},
\]
and high otherwise. This is correct under the energy promise.
\end{lemma}
\begin{proof}
Put $x=3\delta\Delta/16$, so $0<x<1$ and $rx\ge12(n+6)$. If $E_b\le L$, Lemma~\ref{lem:period} gives $1-\delta(L+U)/2\le\lambda-3\delta\Delta/8\le\lambda(1-x)$ since $\lambda\le2$. The last quantity is positive. Hence $a^r\le\lambda^r e^{-rx}<\lambda^r/2$. If $E_b\ge U$, the same bounds give $a\ge\lambda+3\delta\Delta/8\ge\lambda(1+x)$. Since $e^{x/2}\le(1-x/2)^{-1}\le1+x$, we get $a^r\ge\lambda^r e^{6(n+6)}>2^{n+1}e^4\lambda^r$. Now apply Lemma~\ref{lem:wires} in each case.
\end{proof}

\section{A weighted inequality on exterior algebra}\label{sec:exterior}

We need an inequality allowing the preferred parity to vary from wire to wire. There is a difficulty with applying the curvature test of \cite[Definitions~1.10 and~1.13]{CL} directly. For an even wire the weights on $00,01,10,11$ are $1,q,q,1$, unchanged by taking complements. At the empty set the curvature matrix for parameter $\kappa\ge0$ has diagonal $q^2-\kappa q$ and off-diagonal $q^2-1$, obtained by subtracting the pair weight from the product of the singleton weights. Its eigenvalue on $(1,1)$ is $2q^2-1-\kappa q<0$ for $0<q<1/\sqrt2$. Thus neither the weight nor its dual passes the positive semidefiniteness test in that range.

We prove a weighted inequality in which orthogonality will express that a function has mean zero. Let $d$ coordinates, called modes, be partitioned into pairs, and order them so each pair is consecutive. In the complex exterior algebra $\mathcal F=\bigoplus_{j=0}^d\bigwedge^j\mathbb C^d$ take as orthonormal basis the ordered wedges $\ket S$ of the coordinate vectors $e_i$ for $i\in S\subseteq\{1,\ldots,d\}$, including the empty wedge. The bits of $S$ are its occupations. Write $c_i^\dagger$ for left exterior multiplication by $e_i$ and $c_i$ for its adjoint. They respectively add and remove $i$ when possible, with sign $(-1)^{|\{j\in S:j<i\}|}$, and give zero otherwise. Thus, writing $\{A,B\}=AB+BA$, we have
\begin{equation}\label{eq:car}
 \{c_i,c_j^\dagger\}=\delta_{ij}I,\qquad
 \{c_i,c_j\}=\{c_i^\dagger,c_j^\dagger\}=0 .
\end{equation}
Indeed for different modes reversing the order changes just the sign at the later mode whenever both operations are possible. At one mode the two orders of adding and removing give complementary projections, and repeating either operation gives zero.

Give the span $\mathcal L$ of these $2d$ operators the norm in which they are orthonormal. For $D,E$ with coefficient rows $u,v$, \eqref{eq:car} gives
\[
 \{D,E^\dagger\}=uv^*I,\qquad
 \|u\|^2=2^{1-d}\tr(D^\dagger D).
\]
The second equality follows on taking the trace with $E=D$ and proves independence as well.

Take an orthonormal basis $u_1,\ldots,u_d$ of $\mathbb C^d$, and let $a$ be a nonzero multiple of $u_1\wedge\cdots\wedge u_h$, $0\le h\le d$. For $i\le h$ let $d_i$ be creation in $u_i$, that is, $\sum_j (u_i)_j c_j^\dagger$. For $i>h$ take its adjoint instead. These operators have orthonormal coefficient rows and satisfy~\eqref{eq:car} in place of the $c_i$. Indeed the creations in the new basis have pairwise zero anticommutators and their anticommutators with the adjoints are the inner products times $I$. Interchanging creation and annihilation on selected modes preserves these relations. The wedges in the new basis are again orthonormal, since moving adjoints past creations by~\eqref{eq:car} pairs equal indices and an unpaired annihilation kills the empty wedge. They number $2^d$, so form a basis. In this basis $d_i$ acts by signed addition or removal. It has norm at most one and its kernel requires $i$ occupied for $i\le h$ and empty for $i>h$, since distinct surviving basis vectors have distinct images. Hence the joint kernel is $\mathbb C a$.

For $0<q\le1$ let $Q_e$ on each pair be diagonal with entry $1$ on a chosen parity and $q$ on the other. Use the tensor product in occupation coordinates and put
\[
 Q=\bigotimes_e Q_e,\qquad \|z\|_Q^2=\ip{z}{Qz}.
\]

\begin{lemma}\label{lem:weighted}
For $a,d_i,Q$ as above, if $\ip{a}{Q\phi}=0$, then
\[
 \frac{q^2}{4}\|\phi\|_Q^2\le\sum_{i=1}^d\|d_i\phi\|_Q^2 .
\]
\end{lemma}
\begin{proof}
We write $Q$ as an average of positive definite products $W$ with $\ip{a}{W\phi}=0$. Split one factor at a time. In a current product $Q_e\otimes V$, with tensor positions understood, replace $Q_e$ by the two factors
\[
 Q_e\pm\sqrt{1-q^2}\,D .
\]
Here $D$ is zero on the other parity and traceless Hermitian on the chosen parity. The latter space of matrices has real dimension three, with one real diagonal parameter and one complex off-diagonal parameter. The condition $\ip{a}{(D\otimes V)\phi}=0$ gives at most two homogeneous real linear equations. A nonzero solution has opposite nonzero eigenvalues on the chosen block, so scale them to $1,-1$. This keeps the required orthogonality in both products and their average is the old product. The two blocks in a modified factor have eigenvalues $1\pm\sqrt{1-q^2}$ and $q,q$, respectively, so both are positive definite with determinant $q^2$. Make this choice separately in each branch until every pair has been treated.

Fix a resulting product $W$ and put $R=W^{1/2}=\bigotimes_e R_e$. We show that conjugation by $R$ maps $\mathcal L$ onto itself and has inverse of norm at most $2/q$ in the coefficient norm. The matrix $R_e/\sqrt q$ is identity on the other parity and has determinant one on the chosen parity. Its logarithm is zero on the former and traceless on the latter, since the two positive eigenvalues there are reciprocals.

For consecutive modes $j,k=j+1$ put $n_j=c_j^\dagger c_j$ and likewise for $k$. A basis for the traceless matrices on each block, zero on the other, is given by the corresponding row
\[
 \begin{array}{c|ccc}
 \text{even}& n_j+n_k-I & c_j^\dagger c_k^\dagger & c_k c_j\\
 \text{odd}& n_j-n_k & c_j^\dagger c_k & c_k^\dagger c_j .
 \end{array}
\]
Indeed $n_j$ reads the $j$th bit. The middle operators send $00$ to $11$ and $01$ to $10$, respectively, killing the other three inputs. The last operators reverse these maps. Signs from modes before the pair occur twice and cancel. For the commutator $[A,B]=AB-BA$, the identity
$[AB,C]=A\{B,C\}-\{A,C\}B$ and~\eqref{eq:car} show that commutation with the logarithm preserves the span of the four operators on this pair and vanishes on all the others. This also gives the conjugation assertion, since for $H=\log(R_e/\sqrt q)$ the series of $e^{tH}Ce^{-tH}$ at zero has derivatives given by successive commutators with $H$, and converges at $t=1$.

As $1-\sqrt{1-q^2}\ge q^2/2$, the eigenvalues of $R_e$ lie in $[q/\sqrt2,\sqrt2]$. In an eigenbasis, inverse conjugation multiplies each matrix entry by a ratio at most $2/q$. The sum of the squared absolute entries is $\tr(C^\dagger C)$, proportional to the squared coefficient norm on $\mathcal L$. On each pair's subspace all the other conjugations are identity. Squaring and adding over this orthogonal direct sum gives the same inverse bound $2/q$ for the full conjugation.

Set $D_i=R d_i R^{-1}$, let $C$ have their coefficient rows, and put $K=CC^*$. For every row $z$, the original combination $\sum_i z_i d_i$ has coefficient norm $\|z\|$. Hence $zKz^*=\|zC\|^2\ge(q^2/4)\|z\|^2$. We have $\{D_i,D_j^\dagger\}=K_{ij}I$, while $\{D_i,D_j\}=0$ by conjugation. Thus the column $b=K^{-1/2}D$ satisfies~\eqref{eq:car}, since $K^{-1/2}KK^{-1/2}=I$.

The operators $P_i=b_i^\dagger b_i$ are commuting self-adjoint projections. Indeed
$P_i^2=b_i^\dagger(I-b_i^\dagger b_i)b_i=P_i$, and $P_i$ commutes with $b_j,b_j^\dagger$ for $j\ne i$ by two sign changes. Their joint kernel is the joint kernel of the $b_i$, hence $\mathbb C Ra$ by the two invertible transformations. Splitting into range and kernel of each projection in turn preserves the previous splittings by commutativity. On each resulting space outside the joint kernel their sum is at least identity. Since $R\phi\perp Ra$ and $D=K^{1/2}b$, we obtain
\[
 \sum_i\|R d_i\phi\|^2
 =\sum_i\|D_iR\phi\|^2
 \ge \frac{q^2}{4}\sum_i\|b_iR\phi\|^2
 \ge \frac{q^2}{4}\|R\phi\|^2.
\]
The first inequality applies the bound for $K$ to the column of vectors coordinate by coordinate. Both ends are linear in $W$. Averaging gives the assertion for $Q$. The decomposition depends on $\phi$ and is used only in the proof.
\end{proof}

\section{Resampling one gate at a time}\label{sec:bath}

Use any network of Section~\ref{sec:trace} with positive weights satisfying the three triangle inequalities and $0<q\le1$. Give the configurations the probability
\[
 \pi(x)=\pi_q(x)=Z(q)^{-1}q^{D(x)}\prod_v f_v(x_v).
\]
At each step choose a uniform gate $v$ and draw its state from the conditional distribution given the other states $x_{-v}$. This is the heat bath. Write $P$ for its operator on functions, so $Pg(x)$ is the expected next value given $x$. Use the squared norm $\E_\pi |g|^2$.

\begin{proposition}\label{prop:gap}
The operator $P$ is self-adjoint, preserves constants, and has spectrum in $[0,1-q^6/(16G)]$ on the functions of mean zero.
\end{proposition}
\begin{proof}
For each gate choose complex numbers $p_{ij}$, $1\le i<j\le4$, with
\[
 |p_{ij}|^2=f_v(\{i,j\}),\qquad p_{12}p_{34}-p_{13}p_{24}+p_{14}p_{23}=0 .
\]
Indeed the moduli of the three products are the three weights $A,B,C$ in this order. As an angle goes from zero to $\pi$, $|A+Ce^{i\theta}|$ runs from $A+C$ to $|A-C|$, so it takes the value $B$. Use $A,A+Ce^{i\theta},Ce^{i\theta}$ for the products, putting each phase in one member of its disjoint pair. This includes equality in the triangle inequalities. In these local coordinates the two-vector $\sum_{i<j}p_{ij}e_i\wedge e_j$ equals
\[
 \left(e_1-\frac{p_{23}}{p_{12}}e_3-\frac{p_{24}}{p_{12}}e_4\right)
 \wedge(p_{12}e_2+p_{13}e_3+p_{14}e_4),
\]
since the coefficient of $e_3\wedge e_4$ on the right is $(p_{13}p_{24}-p_{14}p_{23})/p_{12}$ and $p_{12}\ne0$.

Take the ports as modes ordered by wires and wedge these two-vectors over the gates to get $a$. Each configuration comes from exactly one choice of a term at every gate, with a possible sign from ordering. No other occupations occur. Thus $|a_x|^2=\prod_v f_v(x_v)$. At each gate take an orthonormal basis of the plane of its two factors and complete it within that gate. Changing basis in the plane only multiplies its wedge by a nonzero determinant. The gates use disjoint modes, so this gives $a$ as in Section~\ref{sec:exterior} with two occupied and two empty orbitals per gate. Each of the resulting four $d_i$ at $v$ is a combination of creations or annihilations on its ports.

Let $g$ be a real function of mean zero. Put $\phi_x=g(x)a_x$ on configurations and zero elsewhere. Taking the chosen parity of each wire for $Q$ in Lemma~\ref{lem:weighted} gives
\[
 \ip{a}{Q\phi}=Z(q)\E_\pi g=0,\qquad
 \|\phi\|_Q^2=Z(q)\Var_\pi g.
\]
For a $d_i$ at $v$, fix the occupations $y$ outside $v$ and write $a_y,\phi_y$ for the projections onto this slice. Creation and annihilation at $v$ may have signs depending on $y$ but preserve $y$, so the projection commutes with $d_i$. In particular $d_i a_y=0$. Slices with $a_y=0$ contribute nothing. On the others put $m_y=\E_\pi[g\mid x_{-v}=y]$.

Write $Q_{\rm out}(y)$ for the product of factors on wires missing $v$. At most four wires meet $v$. On the entire slice, even when $d_i$ has changed the occupation count at $v$, every diagonal entry of $Q$ lies between $q^4Q_{\rm out}(y)$ and $Q_{\rm out}(y)$. Consequently
\[
 \|d_i\phi_y\|_Q^2
 \le Q_{\rm out}(y)\|\phi_y-m_y a_y\|^2
 \le q^{-4}\|\phi_y-m_y a_y\|_Q^2,
\]
using $\|d_i\|\le1$. The sum of the last squared norms over $y$ is $Z(q)\E_\pi\Var_\pi(g\mid x_{-v})$ by the formula for $|a_x|^2$. The slices are orthogonal also in the weighted norm. Summing over the four operators per gate and applying Lemma~\ref{lem:weighted} gives
\[
 \Var_\pi g\le16q^{-6}\sum_v \E_\pi\Var_\pi(g\mid x_{-v}).
\]

Resampling at $v$ acts by conditional expectation, the orthogonal projection onto functions of $x_{-v}$, since the residual has mean zero on every slice. Thus $P$ is an average of projections fixing constants and $0\le P\le I$. The last sum divided by $G$ is $\ip{g}{(I-P)g}_\pi$, as each term is the squared norm of the residual. The asserted upper bound follows on mean-zero eigenfunctions, taking real and imaginary parts separately.
\end{proof}

\section{The randomized algorithm}\label{sec:algorithm}

\begin{lemma}\label{lem:estimate}
For a network of Section~\ref{sec:trace} with positive rational weights at most $2$ satisfying the triangle inequalities, a randomized algorithm produces a rational $\widehat Z$ within a factor two of $Z(1/M)$ with probability at least $31/32$. Its worst-case bit time is polynomial in the length of the explicit network and its weights.
\end{lemma}
\begin{proof}
Use
\[
 J=2M(M-1),\qquad q_j=1-\frac{j}{2M^2}\quad(0\le j\le J),\qquad S=512J.
\]
Here $M\ge2$ and $q_J=1/M$. Start with $Z(1)=\prod_v\sum_A f_v(A)$, summing over the six states at each gate. For $j<J$,
\[
 \rho_j=\frac{Z(q_{j+1})}{Z(q_j)}
 =\E_{\pi_{q_j}}\left(\frac{q_{j+1}}{q_j}\right)^{D(x)}.
\]
The variable averaged lies in $[1/2,1]$, since $q_{j+1}/q_j\ge1-1/(2M)$, $D(x)\le M$, and $(1-u)^M\ge1-Mu$ for $0\le u\le1$ by induction. Estimate $\rho_j$ by its sample mean $A_j$ from $S$ draws, and put $\widehat Z=Z(1)\prod_{j<J} A_j$.

First suppose all $JS$ draws are independent and exact. A variable in $[0,1]$ has variance at most $1/4$ by taking squared deviations from $1/2$. Hence $A_j/\rho_j$ has mean one and variance at most $1/S$, by independence and $\rho_j\ge1/2$. Their product $Y=\widehat Z/Z(1/M)$ has mean one and
\[
 \E(Y-1)^2=\E Y^2-1\le (1+1/S)^J-1\le e^{1/512}-1\le 2/512,
\]
using $e^u\le1/(1-u)$ for $0\le u<1$. The probability of $|Y-1|\ge1/2$ is at most four times this bound, or $1/64$.

We give a finite simulation for all the draws. Choose an integer $F\ge0$ with all gate weights at least $2^{-F}$, for example the largest denominator bit length. There are $6^G$ configurations and each product of gate weights is at most $2^G$. At every stage
\[
 \min_x\pi_{q_j}(x)\ge (2^{-F}/12)^G M^{-M}\ge2^{-H},
 \qquad H=G(F+4)+M\lceil\log_2 M\rceil .
\]
For each draw start a fresh heat bath at a fixed configuration and run
\[
 T=16GM^6\big(H+\lceil\log_2(128JS)\rceil+1\big)
\]
steps. For exact transitions self-adjointness gives $\E_\pi[h(Pg)]=\E_\pi[(Ph)g]$ for a density $h$ and test function $g$, where $\pi=\pi_{q_j}$. Thus $Ph$ is the next density. From state $x$ the initial density is $\mathbf 1_{\{x\}}/\pi(x)$, so its difference from one has squared norm $1/\pi(x)-1$. By Proposition~\ref{prop:gap} and $q_j\ge 1/M$ this difference has norm after $T$ steps at most
$2^{H/2}\exp(-T/(16GM^6))$. Total variation distance, half the sum of absolute probability differences, is half the mean absolute density difference under $\pi$, hence at most half this bound since the absolute difference has nonnegative variance. This is at most $1/(128JS)$ since $e>2$.

At a step list all $6G$ choices of gate and new state. For each gate normalize the six products of its weights and the incident wire factors with the other gates fixed, then divide the probabilities by $G$. Round cumulative probabilities down to multiples of $2^{-\ell}$, leaving the last at one, with
\[
 \ell=\lceil\log_2(128JST\cdot6G)\rceil .
\]
Draw a uniform integer $i$ in $[0,2^\ell)$ with $\ell$ fair bits and use the interval containing $i2^{-\ell}$, including only left endpoints. Each interval length changes by at most $2\cdot2^{-\ell}$, giving total variation error at most $6G2^{-\ell}$ per step. Applying a stochastic matrix cannot increase the sum of absolute differences, by the triangle inequality and row sums one. Replacing the steps one at a time therefore costs at most $1/(128JS)$ per draw. Using fresh bits, we may replace the draw laws in the product one at a time too, since adjoining an independent law leaves total variation unchanged. Including mixing, the total distance is at most $2JS/(128JS)=1/64$. This bounds the increase in any event probability since the positive probability differences sum to the distance. Total failure is at most $1/32$.

All counts are polynomial. Integer comparisons with powers of two give the ceilings of binary logarithms. Each step recomputes its probabilities with at most four wire factors per state and $6G$ terms per cumulative sum. Each observation uses a power of exponent at most $M$. A product of integers has at most the sum of their bit lengths. For a sum of rationals use the product denominator, so the numerator is a sum of products, costing at most another $\lceil\log_2 h\rceil$ bits for $h$ summands. Thus all probabilities, means and products have polynomial bit length. Digit addition, multiplication and long division take polynomial bit time on every coin sequence.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If there are edges, form the network of Lemma~\ref{lem:wires}, recording first and last uses to close each wire. Apply Lemmas~\ref{lem:estimate} and~\ref{lem:compare}. The counts $\beta,r,G$ are polynomial in $N,W,1/\Delta$. The preceding bit bounds apply also to $W$, the gate entries and the comparison with $a^r$. Fractions can be reduced or tested by successive Euclidean divisions, which preserve the common divisors and at least halve the smaller positive operand within two steps. Even scanning a sequential list per access costs polynomial time. For fixed $k$ test~\eqref{eq:size} before construction to bound the time on all words.
\end{proof}

\section{A fixed interaction}

\begin{proof}[Proof of Theorem~\ref{thm:fixed}]
For amplification, in $t$ independent trials with failure probability at most $1/3$ each, the count of failures has mean at most $t/3$ and variance at most $t/4$. On at least $t/2$ failures its squared deviation is at least $(t/6)^2$, so this event has probability at most $9/t$.

Suppose first that the approximation algorithm exists. Test the size promises on the word without the coefficient. Run the approximator $145$ times with $j=\lceil16W/\Delta\rceil$, which has polynomial unary length under~\eqref{eq:size}. Replace invalid outputs by zero, clip the answers to $[-1,1]$ and take their median $c$. With probability at least $1-9/145$ a majority lie within $\Delta/(16W)$ of $b$, and so does the median. Theorem~\ref{thm:main} with fresh bits gives failure probability at most $9/145+1/32<1/3$, in polynomial time since the output lengths are polynomial.

Conversely suppose the decision algorithm exists. Given $j$, put $\eps=1/(j+1)$ and $s=2(j+1)$. A single edge of weight one on $s+2$ vertices has minimum $E=b-1$ by the Bell eigenvalues. Use this graph with thresholds
\[
 L_i=-2+i\eps,\qquad U_i=-2+(i+1)\eps,\qquad 0\le i<s .
\]
Every word satisfies~\eqref{eq:size} since $1/\Delta=j+1$ and $N\ge s+2$. Use a majority of $72s+1$ independent runs for each pair. Except with probability at most $s\cdot9/(72s+1)<1/8$ all promised answers are correct. A query with $L_i<E<U_i$ may give either answer and still takes polynomial time. Let $h$ count high answers. All intervals ending at or below $E$ give high and all starting at or above $E$ give low. Thus $h$ lies between the floor and ceiling of $(E+2)/\eps$, also when $E$ is a grid point. Output $-1+h\eps$, within $\eps$ of $b$. There are polynomially many trials on words of polynomial length.

Finally, let $t$ bound the approximator's time on unary $j$. Run it on all $2^t$ coin strings of length $t$, ignoring unused bits. A majority of the outputs are within $\eps$ of $b$. Taking the median of all outputs, counting invalid ones as zero, gives a deterministic approximation and proves computability.
\end{proof}

\section{Formal verification and provenance}\label{sec:provenance}

\subsection*{Lean}
The declaration \texttt{EPRStar.eprStarBPP} proves the two conclusions in Lean~4 (version 4.35.0) with Mathlib (commit \texttt{56a005855ea17e0b0958f73ec801ae140b0a1679}). There are no assumed theorems. The ColdHarvest client built the project and replayed the proof with Lean's kernel on the author's computer. An AI model judged the match between the statement and the question.

The encoding is that of Section~\ref{sec:intro}. A finite transition table acts on one two-way infinite tape with symbols blank, zero and one. Input and head start at cell zero. Each step uses a fresh fair bit, writes a symbol and moves one cell left or right. Halting with one at cell zero means low. The statement includes existence of the least real eigenvalue and uses the two threshold implications. It gives the matrix entrywise. For $z=1$ on equal bits and $-1$ on unequal bits the Bell projections give diagonal and double-flip entries $(b-z)/2$ and $(1-bz)/2$ before weighting.

Put $p_d(t)=(t+2)^d$. With $c$ supplied, a single table halts on valid words on all coin strings by $p_d(N+R)$ for a fixed $d$ and every integer $R\ge\max(W,1/\Delta)$. For each such $R=p_k(N)$, $k\ge0$ integral, the success bound at this clock is $31/32$ for every $b\in[-1,1]$ satisfying~\eqref{eq:access}. The table receives none of $b,k,R$. With $c$ omitted, the statement gives Theorem~\ref{thm:fixed} for every $b\in[-1,1]$ and integer $k>0$. The decision and approximation tables have success at least $2/3$ and halt by $p_d(N)$ on all words and $p_d(j)$ on unary $j$, respectively, with possibly different exponents. Rational output begins at cell zero and ends with a blank. For computability a table must halt with the required accuracy on each unary $j$ with all coins zero, without a time bound.

The formal proof uses different numerical bounds and estimates a differently softened trace by fixing gates successively. With penalty parameter $q$, two factors on each wire give weights $1+q^2$ and $2q$ for equal and unequal original bits, respectively. The particular constants in the intermediate lemmas and the successive ratios in Section~\ref{sec:algorithm} are not part of the formal claim. The Lean files are at \url{https://doi.org/10.5281/zenodo.25668083} and on the run's page at \url{https://coldharvest.io/run/207}.

\subsection*{Use of AI}
The mathematics in this paper was produced by AI systems, as follows.
\begin{itemize}
\item GPT-6.3 Astra (OpenAI) wrote short scouting notes on the problem in a quick look before the run. The notes were given to the run and are on its page.
\item GPT-6.3 Astra (OpenAI), given those notes, wrote and criticized the proof in run 207 of ColdHarvest, a public record of AI attempts on open problems.
\item GPT-6.3 Astra (OpenAI) wrote the Lean proof and compared its statement with the question.
\item GPT-6.3 Astra (OpenAI) wrote this paper from the run's proof. Claude Opus 5.6 \mbox{(Anthropic)} directed the drafting.
\end{itemize}
The author built ColdHarvest and directed the work. To our knowledge, no human expert has checked the proofs.

\subsection*{Earlier work}
The closest results we know are those of Chen and Liu~\cite{CL} for ordinary EPR and Zhang and Cui~\cite{ZC} for bipartite graphs, discussed in the introduction. We found no earlier answer to this question in searches through December 26, 2026, but those searches were not exhaustive.


\begin{thebibliography}{9}

\bibitem{AL} A. Apte, E. Lee, K. Marwaha, O. Parekh, L. Sinjorgo and J. Sud, \emph{A 0.8395-approximation algorithm for the EPR problem}, \href{https://arxiv.org/abs/2512.09896v1}{arXiv:2512.09896v1}, 2025.

\bibitem{CL} X. Chen and K. Liu, \emph{An FPRAS for counting common bases of two matroids}, \href{https://arxiv.org/abs/2610.06724v2}{arXiv:2610.06724v2}, 2026.

\bibitem{JN} N. Ju and A. Nagda, \emph{Improved approximation algorithms for the EPR Hamiltonian}, APPROX/RANDOM 2025, LIPIcs, Art.~24. \href{https://doi.org/10.4230/LIPIcs.APPROX/RANDOM.2025.24}{doi:10.4230/LIPIcs.APPROX/RANDOM.2025.24}.

\bibitem{MS} K. Marwaha and J. Sud, \emph{A complexity phase transition at the EPR Hamiltonian}, \href{https://arxiv.org/abs/2604.13026v1}{arXiv:2604.13026v1}, 2026.

\bibitem{Q14} K. Marwaha and J. Sud, \emph{Is the $\mathrm{EPR}^*$ problem in $\BPP$?}, Singlet, \href{https://marwahaha.github.io/singlet/questions/q14/}{Question~14}, September 17, 2026.

\bibitem{ZC} X. Zhang and Z. Cui, \emph{Augmented EPR: positive results and the limits of a counting reduction}, Physics Commons, December 16, 2026, \href{https://github.com/DelicateNorman/pc-open-questions-20261216/blob/main/epr/bipartite.md}{bipartite reduction} and \href{https://github.com/DelicateNorman/pc-open-questions-20261216/blob/main/epr/gauges.md}{odd cycles}.

\end{thebibliography}
\end{document}